\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{geometry}
\usepackage{enumitem}
\usepackage{booktabs,longtable,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalize]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\title{Linear-extension sums that factor into linear forms}
\author{V.\,R.~Alagappan\\[2pt]\small Indian Institute of Science Education and Research (IISER) Tirupati}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
For a finite poset $P$ on $\{1,\dots,n\}$ let
$\Phi_P(x)=\sum_{w}\prod_{k=1}^{n}(x_{w_1}+\dots+x_{w_k})^{-1}$, the sum over all
linear extensions $w$ of $P$. Boussicault, F\'eray, Lascoux and Reiner, and F\'eray and
Reiner, showed that when $P$ is a forest with duplications, $\Phi_P$ is a quotient of
two products of linear forms with an explicit numerator. We prove the converse: if
$\Phi_P$ equals any quotient of products of real linear forms, then $P$ is a forest
with duplications. Equivalently, $\Phi_P$ factors in this way if and only if $P$
contains none of F\'eray and Reiner's three forbidden induced subposets, if and only if
no element of $P$ has two distinct ``duplication neighbours''. The proof deletes a
minimal or maximal element and keeps track of the factorisation. It uses three exact
non-splitting certificates for the forbidden posets and a finite check of their $75$
one-point extensions. The whole argument is formalised in Lean~4 with Mathlib.
\end{abstract}

\section{Introduction}

Let $P$ be a finite poset on a set $V$ with $|V|=n$, let $\mathcal L(P)$ be its set of
linear extensions, written as words $w=w_1\cdots w_n$, and put $X^S=\sum_{v\in S}x_v$
for $S\subseteq V$. Define
\begin{equation}\label{eq:Phi}
\Phi_P(x)=\sum_{w\in\mathcal L(P)}\ \prod_{k=1}^{n}\frac{1}{X^{\{w_1,\dots,w_k\}}}
\ \in\ \R(x_v:v\in V).
\end{equation}
This is the valuation of the weight cone of $P$ studied by Boussicault, F\'eray,
Lascoux and Reiner \cite{BFLR12}. They showed that $P$ is a forest (every element is
covered by at most one element) if and only if $\Phi_P=1/\prod_{v\in V}X^{\downarrow v}$,
where $\downarrow v=\{a\in V:a\le v\}$ \cite[Cor.~5.3]{BFLR12}, and that the smallest denominator of
$\Phi_P$ is the product of $X^J$ over the connected order ideals $J$
\cite[Cor.~5.2]{BFLR12}. F\'eray and Reiner \cite{FR12} introduced \emph{forests with
duplications}, built from one-element posets by disjoint union, hanging, and
duplicating a hanger. They proved that these are exactly the posets whose $P$-partition
ring is a complete intersection \cite[Thms.~1.3 and~10.6]{FR12}, exactly the posets
with no induced copy of three posets $P_1,P_2,P_3$ \cite[Thm.~10.5]{FR12}, and that
for them the generating functions factor explicitly \cite[Thm.~1.1, Sec.~4]{FR12}.
Combining this with the fact that a complete-intersection presentation makes such
valuations factor \cite[Prop.~2.5]{BFLR12}, one obtains that $\Phi_P$ is then a quotient
of products of linear forms; formula~\eqref{eq:product} below makes this explicit. See
also \cite{Zhou16,Davis18}.

Call $\Phi_P$ \emph{product-linear} if
\begin{equation}\label{eq:RPLC}
\Phi_P=\frac{\ell_1\cdots\ell_p}{m_1\cdots m_q}
\end{equation}
for some nonzero real linear forms $\ell_i,m_j$ in the variables $x_v$; arbitrary signs
and cancellation are allowed, and a nonzero constant may be absorbed into a form. Call two
incomparable elements $u,v\in V$ \emph{duplication neighbours} if some element $a$ satisfies
$a<u$ and $a<v$.

\begin{theorem}\label{thm:main}
For a finite poset $P$ the following are equivalent:
\begin{enumerate}
\item[\textup{(i)}] $\Phi_P$ is product-linear;
\item[\textup{(ii)}] $P$ has no induced subposet isomorphic to $P_1$, $P_2$ or $P_3$
(Figure~\ref{fig:forbidden});
\item[\textup{(iii)}] no element of $P$ has two distinct duplication neighbours.
\end{enumerate}
By \cite[Thms.~10.5 and~10.6]{FR12} these hold exactly when $P$ is a forest with duplications.
When they hold,
\begin{equation}\label{eq:product}
\Phi_P=\frac{\prod_{\{u,v\}}\bigl(X^{\downarrow u}+X^{\downarrow v}\bigr)}
{\prod_{v\in V}X^{\downarrow v}\cdot\prod_{\{u,v\}}X^{\downarrow u\cup\downarrow v}},
\end{equation}
where both products over $\{u,v\}$ run over the unordered pairs of duplication
neighbours.
\end{theorem}

The implication (iii)$\Rightarrow$(i), with formula~\eqref{eq:product}, is known in the
equivalent language of forests with duplications (see above); we include a short
proof to keep the paper self-contained. The implication (ii)$\Rightarrow$(iii) is an
elementary case analysis. The new content is (i)$\Rightarrow$(ii): no cancellation of
linear forms can make $\Phi_P$ product-linear outside this class. We did not find this
converse stated or conjectured in \cite{BFLR12,FR12,Zhou16,Davis18}, nor in the papers
that MathSciNet and zbMATH list as citing them (searched December 2026).

\begin{figure}[h]
\centering
\[
P_1:\ 3<0,\ 3<1<2;\qquad
P_2:\ 3<1,\ 3<2,\ 4<0,\ 4<2;\qquad
P_3:\ 3<0,\ 3<1,\ 3<2.
\]
\caption{The three forbidden posets of \cite{FR12}, given by their cover relations.
$P_1$ is a bottom below an element and a two-chain; $P_2$ is a zigzag with two
minima and three maxima; $P_3$ is a bottom below three maxima.}\label{fig:forbidden}
\end{figure}

\begin{sloppypar}
\paragraph{Formal verification.} Theorem~\ref{thm:main} is formalised in Lean~4 with
Mathlib. The main declaration is \texttt{RPLC.hasRPLC\_iff\_isFWD}, together with
\texttt{RPLC.isFWD\_iff\_EMatching}, \texttt{RPLC.Phi\_eq\_Rfun} (formula~\eqref{eq:product}),
\texttt{RPLC.no\_forbidden\_of\_hasRPLC}, \texttt{RPLC.critical\_deletion\_for\_pattern},
\texttt{RPLC.hasRPLC\_delete\_of\_isMin}, \texttt{RPLC.hasRPLC\_delete\_of\_isMax} and
\texttt{RPLC.containsForbidden\_of\_not\_EMatching}. The ancillary build log (Lean
4.33.1) ends with \texttt{BUILD OK}, and every declaration it reports depends only on
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The SHA-256 hashes of
the ancillary Lean files agree with those in the accompanying release report. The Mathlib
revision was not recorded. The written proofs below follow the formal ones in outline but
are self-contained.
\end{sloppypar}

\section{Preliminaries}

\begin{lemma}[recurrence]\label{lem:rec}
$X^V\Phi_P=\sum_{v}\Phi_{P\setminus v}$, the sum over maximal elements $v$ of $P$,
with $\Phi_\emptyset=1$.
\end{lemma}
\begin{proof}
The last letter of a linear extension is a maximal element $v$, the last factor in
\eqref{eq:Phi} is $1/X^V$, and the remaining word is a linear extension of
$P\setminus v$.
\end{proof}

\begin{lemma}\label{lem:reduced}
$\Phi_P$ is product-linear if and only if, writing $\Phi_P=N/D$ with coprime
polynomials, the numerator $N$ is a constant times a product of linear forms.
\end{lemma}
\begin{proof}
If \eqref{eq:RPLC} holds then $N\cdot m_1\cdots m_q=c\,D\cdot\ell_1\cdots\ell_p$ for a
constant $c\ne0$. Since $N$ is coprime to $D$, it divides $\ell_1\cdots\ell_p$ in the
unique factorisation domain $\R[x]$, so it is a constant times a product of some
$\ell_i$. Likewise $D$ divides $m_1\cdots m_q$. The converse is clear.
\end{proof}

\begin{lemma}[critical posets]\label{lem:critical}
None of $\Phi_{P_1},\Phi_{P_2},\Phi_{P_3}$ is product-linear.
\end{lemma}
\begin{proof}
Write $\Phi_{P_k}=N_k/D_k$ in lowest terms. If $\Phi_{P_k}$ were product-linear, then by
Lemma~\ref{lem:reduced} $N_k=c\prod_i\ell_i$ with real linear forms $\ell_i$. For any
$a,b\in\R^V$ the polynomial $N_k(a+tb)=c\prod_i\bigl(\ell_i(a)+t\,\ell_i(b)\bigr)$ is then a
product of real polynomials of degree at most one, so all its complex roots are real.
Direct computation gives the reduced numerators; they are homogeneous of degrees
$2,3,4$, and the denominators $D_k$ are products of the forms $X^J$ over the connected
order ideals $J$. For example
\[
N_1=x_0^2+2x_0x_1+x_0x_2+3x_0x_3+x_1^2+x_1x_2+4x_1x_3+2x_2x_3+3x_3^2,
\]
and $N_2,N_3$ are listed in the ancillary output. Now restrict to the lines
\begin{align*}
P_1:&\ (x_0,x_1,x_2,x_3)=(t,0,0,1), & N_1&=t^2+3t+3,\\
P_2:&\ (x_0,\dots,x_4)=(0,1,0,t,t), & N_2&=t\,(20t^2+15t+3),\\
P_3:&\ (x_0,x_1,x_2,x_3)=(0,0,1,t), & N_3&=2t\,(t+1)(3t^2+3t+1).
\end{align*}
The quadratic factors have discriminants $-3$, $-15$ and $-3$, so each restriction has a
non-real root, a contradiction. (The Lean proofs
\texttt{NovelCollapse.Shared.not\_isRPLC\_P1}, \texttt{\_P2}, \texttt{\_P3} use the same
method with other lines.)
\end{proof}

\section{Deletion descent}

\begin{proposition}\label{prop:descent}
If $\Phi_P$ is product-linear and $z$ is a minimal or a maximal element of $P$, then
$\Phi_{P\setminus z}$ is product-linear.
\end{proposition}

\begin{proof}
Write $Q=P\setminus z$ and $y=(x_v)_{v\ne z}$.

\emph{$z$ minimal.} Split \eqref{eq:Phi} according to whether $w_1=z$. If $w_1=z$, the
first factor is $1/x_z$ and $w_2\cdots w_n$ runs over $\mathcal L(Q)$; the other prefixes
are $\{z\}\cup S$ with $S$ a prefix of $w_2\cdots w_n$. If $w_1\ne z$, every prefix either
avoids $z$ or contains both $z$ and $w_1$, so no factor $1/x_z$ occurs. Hence
\[
x_z\Phi_P=A+x_zH,\qquad A=\sum_{w'\in\mathcal L(Q)}\prod_{k}\frac{1}{x_z+X^{\{w'_1,\dots,w'_k\}}},
\]
where $H$ is the sum over $w_1\ne z$. Every denominator in $A$ and $H$ is a product of
forms $X^S$ with $S\ne\{z\}$, which do not vanish identically on the hyperplane
$x_z=0$. So $x_z\Phi_P$ is regular along $x_z=0$, and its restriction there is
$A|_{x_z=0}=\Phi_Q$.
In terms of the discrete valuation $\nu$ of $\R(x)$ attached to the prime $x_z$, this
says $\nu(x_z\Phi_P)=0$ (as $\Phi_Q\ne0$).
Now apply \eqref{eq:RPLC}. Collect the forms proportional to $x_z$:
$x_z\Phi_P=c\,x_z^{\kappa}F$, where $c\ne0$, $\kappa\in\Z$ and $F$ is a quotient of products of
linear forms $a x_z+\ell'(y)$ with $\ell'\ne0$. Each such form has $\nu=0$ and restricts to the
nonzero form $\ell'$, so $\nu(F)=0$ and $F|_{x_z=0}$ is a quotient of products of nonzero
linear forms in $y$. Comparing valuations gives $\kappa=0$; restricting to $x_z=0$ then gives
$\Phi_Q=c\,F|_{x_z=0}$, which is product-linear.

\emph{$z$ maximal.} Substitute $x_z=1/s$. A prefix containing $z$ contributes
$1/(1/s+X^S)=s/(1+sX^S)$, with $S$ the rest of the prefix. If $w_n=z$, exactly one prefix
contains $z$. If $z=w_k$ with $k<n$, then $n-k+1\ge2$ prefixes do. Hence
\[
s^{-1}\Phi_P(1/s,y)=\frac{\Phi_Q(y)}{1+sX^{V\setminus z}}+s\,H(s,y)
\]
with $H$ regular at $s=0$ (its denominators are forms $X^S$ free of $x_z$ and factors
$1+sX^S$). So the left side has $s$-adic valuation $0$ and restricts at $s=0$ to $\Phi_Q$;
here $x_z\mapsto 1/s$ is an automorphism of $\R(x)$. On the
other hand, a linear form $\ell=a x_z+\ell'(y)$ becomes $(a+s\ell')/s$ if $a\ne0$ and stays
$\ell'$ if $a=0$. So $s^{-1}\Phi_P(1/s,y)=c\,s^{\kappa}F$, where $F$ is a quotient of
products of factors $a+s\ell'$ ($a\ne0$) and forms $\ell'\ne0$, all nonzero at $s=0$. Comparing
$s$-adic valuations gives $\kappa=0$, and restricting to $s=0$ shows that $\Phi_Q$ is a
nonzero constant times a quotient of products of the forms $\ell'$ coming from factors
with $a=0$.
\end{proof}

\section{The converse}

\begin{lemma}[one-point extensions]\label{lem:ext}
Let $Q$ be one of $P_1,P_2,P_3$ and let $Q^+=Q\cup\{w\}$ be any poset containing $Q$ as an
induced subposet with one extra element. Then $Q^+$ has a minimal or maximal element
$z$ such that $Q^+\setminus z$ contains an induced copy of $P_1$, $P_2$ or $P_3$.
\end{lemma}
\begin{proof}
$Q^+$ is determined by the down-set $D=\{q:q<w\}$ and the up-set $U=\{q:w<q\}$ in $Q$,
which must be a down-set and an up-set of $Q$, disjoint, with $d<u$ for all $d\in D$,
$u\in U$. There are $19$, $32$ and $24$ such labelled extensions of $P_1,P_2,P_3$. For each
one a suitable $z$ exists, by an exhaustive computer check. This finite check is carried out by kernel
evaluation in Lean (\texttt{finite\_extension\_fact\_P1}, \texttt{\_P2},
\texttt{\_P3}, without \texttt{native\_decide}) and independently by
\texttt{verify\_rplc.py}.
\end{proof}

\begin{proposition}\label{prop:noforb}
If $\Phi_P$ is product-linear, then $P$ has no induced $P_1$, $P_2$ or $P_3$.
\end{proposition}

\begin{proof}
Strong induction on $|P|$. Suppose $\Phi_P$ is product-linear and $P$ contains an
induced copy $Q$ of some $P_k$.

If $Q=P$, this contradicts Lemma~\ref{lem:critical}.

If some minimal or maximal element $u$ of $P$ lies outside $Q$, then $\Phi_{P\setminus u}$ is
product-linear by Proposition~\ref{prop:descent}, and $P\setminus u$ still contains $Q$. This
contradicts the induction hypothesis.

Otherwise every minimal and every maximal element of $P$ lies in $Q$, and there is some
$w\in P\setminus Q$. Apply Lemma~\ref{lem:ext} to the induced subposet $Q^+=Q\cup\{w\}$, obtaining
an element $z$, minimal or maximal in $Q^+$, such that $Q^+\setminus z$ contains a forbidden
poset. We claim $z$ is minimal or maximal in $P$. Say $z$ is minimal in $Q^+$, and let
$x\le z$ in $P$. Choose a minimal element $u$ of $P$ with $u\le x$. Then $u\in Q\subseteq Q^+$
and $u\le z$, so $u=z$ by minimality of $z$ in $Q^+$. Hence $z\le x\le z$, so $x=z$, and
$z$ is minimal in $P$. The maximal case is symmetric. Now $\Phi_{P\setminus z}$ is
product-linear by Proposition~\ref{prop:descent}, and $P\setminus z$ contains the forbidden poset
found in $Q^+\setminus z$, again contradicting the induction hypothesis.
\end{proof}

\begin{proposition}\label{prop:iii}
If $P$ has no induced $P_1$, $P_2$ or $P_3$, then no element has two distinct duplication
neighbours.
\end{proposition}

\begin{proof}
Suppose $u$ has duplication neighbours $v\ne w$, with $a<u$, $a<v$ and $b<u$, $b<w$.

If $a<w$: when $v\parallel w$, the elements $a<u,v,w$ with $u,v,w$ pairwise incomparable
form an induced $P_3$; when $v<w$ (or $w<v$), the elements $a<u$, $a<v<w$, with $u$
incomparable to $v$ and $w$, form an induced $P_1$. The case $b<v$ is symmetric.

Otherwise $a\not<w$ and $b\not<v$. Then $a\ne w$ and $w\not<a$, since $w\le a<u$ would
contradict $u\parallel w$; so $a\parallel w$, and similarly $b\parallel v$. If $a<b$ then $a<w$, and if $b<a$
then $b<v$; also $a\ne b$ since $a<v$ but $b\not<v$. So $a\parallel b$. If $v<w$ then $a<w$,
and if $w<v$ then $b<v$; so $v\parallel w$. The five elements $a,b<u$, $a<v$, $b<w$ with no
other relations form an induced $P_2$.
\end{proof}

\section{The product formula}

\begin{proposition}\label{prop:formula}
If no element of $P$ has two distinct duplication neighbours, then \eqref{eq:product}
holds. In particular $\Phi_P$ is product-linear.
\end{proposition}

\begin{proof}
Let $R_P$ be the right side of \eqref{eq:product}; $R_\emptyset=1$. By Lemma~\ref{lem:rec} it
suffices to show $X^VR_P=\sum_{v}R_{P\setminus v}$ over maximal $v$, since the hypothesis
passes to $P\setminus v$. Deleting a maximal $v$ changes no down-set $\downarrow u$ with $u\ne v$,
removes no duplication pair not containing $v$ (a common lower bound of $u,u'$ is
never $v$), and creates none.

If $v$ has a duplication neighbour $u$, then $u$ is also maximal. Otherwise $u<y$ for
some $y$, and $y$ is a duplication neighbour of $v$ different from $u$: it lies above a common
lower bound of $u$ and $v$; $y=v$ or $y<v$ would give $u<v$; and $v<y$ is impossible as
$v$ is maximal. So $v$ would have two duplication neighbours.

So the maximal elements split into unpaired ones and pairs $\{u,v\}$ of duplication
neighbours. Deleting an unpaired $v$ multiplies $R_P$ by $X^{\downarrow v}$. Deleting $v$ from a pair
$\{u,v\}$ multiplies it by
$X^{\downarrow v}X^{\downarrow u\cup\downarrow v}/(X^{\downarrow u}+X^{\downarrow v})$, and the two
members of the pair together contribute $X^{\downarrow u\cup\downarrow v}$. It remains to show that
the sets $\downarrow v$ for unpaired $v$ and $\downarrow u\cup\downarrow v$ for pairs partition $V$. Every element
lies below a maximal element. If $x$ lay below two maximal elements $v,v'$ from
different blocks, then $v,v'$ would be duplication neighbours, hence paired, or one of
them would have two neighbours. Either way this is a contradiction.
\end{proof}

Under the same hypothesis, $\downarrow v$ ($v\in V$) and $\downarrow u\cup\downarrow v$ (pairs) are
exactly the connected order ideals, and no denominator form divides the numerator, so
\eqref{eq:product} is reduced. These facts are formalised in
the companion package \texttt{lean/support}
(\texttt{RPLC.connIdeals\_card\_eq}, \texttt{RPLC.reduced\_denominator\_connIdeals});
we do not need them here.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
(i)$\Rightarrow$(ii) is Proposition~\ref{prop:noforb}, (ii)$\Rightarrow$(iii) is Proposition~\ref{prop:iii}, and
(iii)$\Rightarrow$(i) is Proposition~\ref{prop:formula}.
\end{proof}

\begin{example}
For the four-element ``duplicated diamond'' $0<1,2<3$, the pair $\{1,2\}$ are duplication
neighbours and \eqref{eq:product} has one numerator form. At $x=(2,3,4,5)$ both sides
equal $11/7560$. By contrast, a single minimum below three maxima is $P_3$; it is not
product-linear, while its dual, three minima below one maximum, is a forest.
\end{example}

\begin{remark}
Davis \cite[Prop.~2.3]{Davis18} characterises forests with duplications by the condition
that the graph on connected order ideals, with edges between ideals that meet without
being nested, is a matching. Condition (iii) is an element-level form of this; the
equivalence of the two is formalised as \texttt{RPLC.isFWD\_iff\_EMatching}.
By Proposition~\ref{prop:descent}, product-linearity also passes to every convex subposet
$C$ of $P$. Indeed, if $C\ne P$, some element of $P\setminus C$ is minimal or maximal in $P$: take
$t$ minimal in $P\setminus C$; if $t$ is not minimal in $P$, then some $c<t$ lies in $C$, so by
convexity no element of $C$ lies above $t$, and any maximal element of $P$ above $t$ is
outside $C$. Deleting it leaves a poset in which $C$ is still convex, and we repeat.
\end{remark}

\section*{Data and code availability}
The ancillary folder contains the Lean~4 development (\texttt{lean/}: the files compiled
by \texttt{build.sh.log}, the build log \texttt{rplc-completion.log}, the companion package
\texttt{lean/support} with its logs, the release report with file hashes, and
\texttt{SHA256SUMS.log}) and an independent SymPy script
\texttt{verify\_rplc.py}, written separately from the Lean code. The script recomputes
the certificates of Lemma~\ref{lem:critical} and the $75$ extensions of
Lemma~\ref{lem:ext}. For every poset with at most six elements it checks
(ii)$\Leftrightarrow$(iii) and formula~\eqref{eq:product} under (iii) (symbolically up to five
elements, by exact rational evaluation for six). For every poset with at most five
elements violating (iii) it finds a line on which the reduced numerator of $\Phi_P$ has a
non-real root. Its output is \texttt{verify\_output.txt.log}.

\section*{Use of AI tools}
The results, analysis and methods reported in this paper were produced entirely with
AI tools. Language models running on the Open Math OS research platform,
organised as research agents with shared memory, proposed the constructions, the proofs
and the computer checks. The coordinating agents ran on the open-weight models DeepSeek V4.1 Flash (checkpoint 1214), Kimi K3.1 Pro, GLM~5.3, GLM~5.3 Flash and GLM~5.4; some runs also used Mistral~5 Flash, whose weights are not public, so the results are not claimed to come from open-weight models alone. No human contributed to the mathematical content at this stage
of the research. The problems themselves were chosen by AI systems at the author's
prompting; most are open problems posed in the cited literature. The exact computations
were re-run with separately written code, also written by AI systems. The Lean files
produced on Open Math OS were re-examined several times with Claude Opus~5.5 and
Claude Opus~5.6; what has been compiled is stated in the text. The proofs were audited
for errors repeatedly with Claude Opus models. The author prompted the choice of
problems and reviewed the arguments presented here. The text of this paper was also
written mostly by AI systems, with minor changes by the author. Most of the work
reported here was carried out by AI systems. They are not listed as authors only because
arXiv and Hexagon require every author to be a person who can take responsibility for the work, and
the author accepts that responsibility.

\end{document}